\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs,bm}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx,enumitem,longtable,multirow,float,etoolbox,aliascnt}
\usepackage[dvipsnames,table]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,decorations.pathreplacing,patterns,matrix,backgrounds}
\usepackage{xurl}

\usepackage[bookmarksnumbered=true,pdfstartview=FitH,colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\usepackage{bookmark}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]

\theoremstyle{plain}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{example}[theorem]{Example}

\theoremstyle{definition}

\newtheorem{research}{Question}
\microtypesetup{expansion=false}
\allowdisplaybreaks[2]
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\AtBeginEnvironment{research}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{theorem}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{maintheorem}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{lemma}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{proposition}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{corollary}{\Needspace{4\baselineskip}}
\newcounter{argumentindex}
\AtBeginEnvironment{proof}{\Needspace{3\baselineskip}\stepcounter{argumentindex}\label{argument:\arabic{argumentindex}}}
\definecolor{Ink}{HTML}{20384A}
\definecolor{Teal}{HTML}{147D85}
\definecolor{Blue}{HTML}{285F91}
\definecolor{Coral}{HTML}{B54640}
\definecolor{Pale}{HTML}{F0F5F6}
\newcommand{\A}{\mathcal A}
\newcommand{\m}{\mathfrak m}
\newcommand{\F}{\operatorname{Frac}}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Tor}{Tor}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\rank}{rank}

\hypersetup{pdftitle={The finite and wild representation types of controlled Markov coefficient fibres},pdfauthor={Eren Ercan}}
\title[Cubic coefficient fibres in three-state Markov systems]{The finite and wild representation types of controlled Markov coefficient fibres}
\author{Eren Ercan}
\email{eren321@gmail.com}
\begin{document}
\begin{abstract}
With at least two states and two controls, the constant coefficient fibre of a controlled Markov system with mass and readout has finite representation type exactly for two states and two controls. Every other case has a wild quotient with radical square zero. For three states with $m$ controls, in characteristic different from two we compute the entire fibre of dimension $3+(m+1)(1+m+\binom m2)$, all radical layers and the specialization kernel. The generic rank is eleven. Even in a strictly positive uniformly contracting family the specialized matrix image can have dimension four and finite representation type while the fibre encodes simultaneous similarity of arbitrary matrix pairs.
\end{abstract}
\maketitle
\tableofcontents
\medskip
\begin{center}
\refstepcounter{table}\label{tab:results}
\small\textsc{Table \thetable.} Principal results and their proofs.
\end{center}
\noindent
Here $m\ge2$ counts the controls and $N_m=1+m+\binom m2$.
Theorem~\ref{wild} proves the dichotomy over every field by one explicit matrix construction. Corollary~\ref{wild-positive} realizes the wild case on three states with two controls. A coefficient fibre is formed after taking the algebra over the ring of
all coefficients; the matrix image is obtained by evaluating its matrices.
\begin{center}\small
\renewcommand{\arraystretch}{1.18}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.25\linewidth} >{\raggedright\arraybackslash}X >{\raggedright\arraybackslash}p{.15\linewidth}@{}}
\toprule
Object or hypothesis & Conclusion & Result and proof\\
\midrule
Three states, $m$ controls, mass and readout & Generic rank $11$; coefficient fibre dimension $3+(m+1)N_m$; matrix image dimension $4$. All products and radical layers are determined. & \ref{thm:full-fibre}, \S\ref{sec:full-proof}\\[3pt]
Strictly positive constant system & The same fibre occurs in a full parameter box with entries $\ge1/4$ and contraction coefficient $\le1/24$. & \ref{thm:full-fibre}, \eqref{eq:full-positive}\\[3pt]
A simple stationary eigenvalue & The stationary projector recovers the entire affine path algebra. In three states, words of length $\le5$ span the state corner. & \ref{thm:full-path}\\[3pt]
State algebra and a marked row & The coefficient fibre is a triangular extension of the exterior algebra truncated after degree two; its dimension is $m^2+m+3$. & \ref{thm:fibre}, \ref{lem:minimal}\\[3pt]
Specialization of the defining representation & The kernel is a Tor group, with its ideal structure and radical powers computed. & \ref{prop:tor}, \ref{cor:full-tor}\\[3pt]
Two-state controls and readout & A free rank-six algebra has a single polynomial determinant governing its comparison with upper-triangular matrices. & \ref{prop:binary}\\
\bottomrule
\end{tabularx}
\end{center}

\section{Main results}\label{sec:full-main}

Form the algebra generated by all control and observation maps over
the ring of their coefficients. Its fibre at a parameter value retains
the classes of polynomial words before those words act on the specialized
state space. We determine this algebra for three-state Markov systems.

Let $m\ge2$ and let $K$ have characteristic different from two. Take
independent matrices $A_0,\ldots,A_{m-1}\in M_2$, a row $h$, columns
$v_1,\ldots,v_{m-1}$, a stationary coordinate $p\in K^2$, and a scalar
$\gamma$. Let $R_{\rm st}$ be the polynomial ring in these coordinates,
localized at $\delta=\det(I-A_0)$. Set
\begin{equation}\label{eq:stationarycoordinates}
 b_0=(I-A_0)p,\qquad b_i=(I-A_i)p+v_i\quad(i\ge1),
 \qquad g(z)=\gamma+h(z-p).
\end{equation}
The state controls, mass observation and terminal readout are
\[
 T_i=\begin{pmatrix}A_i&b_i\\0&1\end{pmatrix},\qquad
 \ell=(0,0,1),\qquad r=(h,\gamma-hp),
\]
with $v_0=0$. Let $\mathcal P\subseteq M_4(R_{\rm st})$ be the
algebra generated by these maps and the two vertex identities on
$R_{\rm st}\oplus R_{\rm st}^3$. Thus it contains all composable words
in the state controls and the two observations. The coordinate change
retains the whole affine family on the stationary open set, since
$p=(I-A_0)^{-1}b_0$ gives its inverse.

Put $E_m=K\oplus K^m\oplus\Lambda^2(K^m)$ with exterior multiplication
and all products of degree at least three set to zero, and let
$N_m=\dim E_m=1+m+\binom m2$. Choose the coefficient point
\[
 A_i=0,\quad h=0,\quad v_i=0,\quad
 p=(1/3,1/3)^{\mathsf T},\quad \gamma=1/2
\]
when $K=\mathbb R$. Over a general $K$, any fixed values of $p,\gamma$
give the same fibre. A subscript $0$ denotes the module fibre at this point.

\par\noindent\begin{minipage}{\linewidth}
\begin{theorem}[The full marked fibre]\label{index:theorem-57001}\label{thm:full-fibre}
The full path algebra of \eqref{eq:stationarycoordinates} has generic
rank eleven and
\begin{equation}\label{eq:full-fibre}
 \mathcal P_0\simeq
 \begin{pmatrix}
 K&E_m&K\\0&E_m&E_m^{\oplus(m-1)}\\0&0&K
 \end{pmatrix},\qquad
 \dim_K\mathcal P_0=3+(m+1)N_m.
\end{equation}
The left and right $E_m$-actions are regular, and the product from the
upper-middle block through the middle-right block is zero. The direct
upper-right block remains nonzero.

The image of the defining specialized matrices is
$\operatorname{UT}_2(K)\oplus K$, of dimension four. If $I$ is the
kernel of specialization and $J=\rad\mathcal P_0$, then
\begin{align}
 \dim I&=(m+1)N_m-1,&\dim J&=(m+1)N_m,\label{eq:full-kernel-dim}\\
 I^2=J^2,\quad \dim J^2&=m^2+(m+1)\binom m2,
 &\dim J^3&=m\binom m2,\qquad J^4=0.\label{eq:full-radical}
\end{align}
Over $\mathbb R$, this fibre occurs in a full parameter box where every
transition entry is at least $1/4$, the Dobrushin coefficient is at most
$1/24$, and every readout lies in $[15/32,17/32]$.
\end{theorem}
\end{minipage}\par

For two controls the full fibre has dimension $15$, with radical layers
of dimensions $3,5,5,2$. For three controls it has dimension $31$, with
layers $3,7,12,9$. The state space still has three coordinates in every
case. The growth concerns the module over all control coefficients;
the represented state and observation spaces keep their original sizes.

Theorem~\ref{thm:full-fibre} is proved in Section~\ref{sec:full-proof}.
The proof begins with the state algebra and its marked row in
Sections~\ref{sec:main}--\ref{sec:generators}. The stationary projector
in Section~\ref{sec:stationary} then recovers the translation module
and the direct mass observation. Figure~\ref{fig:flagship-fibre} displays
all fifteen basis classes when $m=2$.

\begin{figure}[tp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,font=\small,
 vertex/.style={circle,draw=Ink,fill=white,minimum size=10mm,inner sep=1pt},
 every path/.style={line width=.7pt}]
\node[anchor=west,font=\bfseries] at (0,3.3)
 {Two controls, three physical states, fifteen coefficient classes};
\node[vertex] (out) at (1,0) {$e_o$};
\node[vertex] (state) at (6.4,0) {$e_s$};
\node[vertex] (mass) at (11.8,0) {$e_m$};
\node[below=6mm] at (out) {output};
\node[below=6mm] at (state) {mass-zero plane};
\node[below=6mm] at (mass) {mass};
\draw[->,Coral,thick] (state)--node[above]{$h$}(out);
\draw[->,Blue,thick] (mass)--node[above]{$v$}(state);
\draw[->,Teal,thick] (mass) .. controls (10,3.05) and (2.8,3.05) ..
 node[above=3pt]{$u\ne0$\quad direct mass observation}(out);
\draw[->,Blue] (state) to[out=65,in=115,looseness=6]
 node[above]{$x_1,x_2$}(state);
\node[anchor=west] at (0,-1.32)
 {$x_1^2=x_2^2=0,\qquad x_1x_2=-x_2x_1,\qquad x_ix_jx_k=0$};
\node[anchor=east,Coral] at (12.8,-1.32)
 {$hE_2v=0$};
\draw[gray!50] (0,-1.82)--(12.8,-1.82);
\node[anchor=west,font=\bfseries] at (0,-2.23) {Every basis class, by radical layer};
\node[Teal,anchor=east] at (12.8,-2.23) {green classes survive matrix evaluation};
\node[anchor=east] at (1.6,-2.95) {$\mathcal P_0/J$};
\node[anchor=east] at (1.6,-3.95) {$J/J^2$};
\node[anchor=east] at (1.6,-4.95) {$J^2/J^3$};
\node[anchor=east] at (1.6,-5.95) {$J^3$};
\node[Teal] (eo) at (3,-2.95) {$e_o$};
\node[Teal] (es) at (6.4,-2.95) {$e_s$};
\node[Teal] (em) at (9.8,-2.95) {$e_m$};
\node[Coral] (h) at (3,-3.95) {$h$};
\node[Blue] (xs) at (6.4,-3.95) {$x_1,\ x_2$};
\node[Blue] (v) at (9.8,-3.95) {$v$};
\node[Teal] (u) at (11.2,-3.95) {$u$};
\node[Coral] (hx) at (3,-4.95) {$hx_1,\ hx_2$};
\node[Blue] (xx) at (6.4,-4.95) {$x_1x_2$};
\node[Blue] (xv) at (9.8,-4.95) {$x_1v,\ x_2v$};
\node[Coral] (hxx) at (3,-5.95) {$hx_1x_2$};
\node[Blue] (xxv) at (9.8,-5.95) {$x_1x_2v$};
\foreach \p/\q in {h/hx,hx/hxx}{\draw[->,Coral!65] (\p)--(\q);}
\foreach \p/\q in {xs/xx,v/xv,xv/xxv}{\draw[->,Blue!65] (\p)--(\q);}
\foreach \yy/\n in {-2.95/3,-3.95/5,-4.95/5,-5.95/2}{
 \node[anchor=east] at (12.8,\yy) {$\dim=\n$};
}
\node[anchor=west,align=left] at (4.55,-5.92)
 {$J^4=0$\\$\dim J=12$};
\draw[gray!50] (0,-6.53)--(12.8,-6.53);
\node[anchor=west] at (0,-7.03)
 {$\displaystyle \underbrace{\mathcal P_0}_{\dim=15}
   \ \longrightarrow\
   \underbrace{Ke_o\oplus Ke_s\oplus Ke_m\oplus Ku}_{\dim=4}$};
\node[anchor=east,align=right] at (12.8,-7.03)
 {$\dim\ker=11$\\generic rank $=11$};
\node[anchor=west] at (0,-7.76)
 {$\displaystyle m\text{ controls}:\quad
  \dim\mathcal P_0=3+(m+1)\left(1+m+\binom m2\right)$};
\end{tikzpicture}
\caption{The full coefficient fibre for two controls. The loops
$x_1,x_2$ generate $E_2=K\oplus K^2\oplus\Lambda^2(K^2)$; the row
$h$ and column $v$ generate its regular right and left modules.
Multiplication moves down the displayed radical layers. Every path from
mass through the mass-zero vertex to output vanishes, while the direct
arrow $u$ survives. Matrix evaluation also keeps the three vertex
identities and kills the other eleven classes. Thus its kernel is one
dimension smaller than the radical. The four layer dimensions
$3,5,5,2$ account for the whole fifteen-dimensional fibre.}
\label{fig:flagship-fibre}
\end{figure}

\section{The state algebra and the marked row}
\label{sec:main}

The state algebra and readout module determine two blocks of the full
fibre. We compute them first for generic traceless $2\times2$ controls;
independent scalar traces can then be adjoined without changing the
calculation at the origin.

Let $K$ have characteristic different from two, let $m\ge2$, and put
\begin{equation}\label{eq:ring}
 R=K[a_i,b_i,c_i\ (1\le i\le m),h_0,h_1],\qquad
 X_i=\begin{pmatrix}a_i&b_i\\c_i&-a_i\end{pmatrix},\qquad
 h=(h_0,h_1).
\end{equation}
We use the \emph{full coefficient ring} $R$: all matrix entries are
scalars. Define
\begin{equation}\label{eq:objects}
 B=R\langle X_1,\ldots,X_m\rangle\subset M_2(R),\qquad
 M=hB\subset R^{1\times2},\qquad
 \A=\begin{pmatrix}R&M\\0&B\end{pmatrix}\subset M_3(R).
\end{equation}
The diagonal vertex identities belong to $\A$. Its upper-right block
records the specified row and all its compositions with the controls.
Let $\m$ be the ideal generated by every variable in \eqref{eq:ring}.
For an $R$-module $N$, write $N_0=N/\m N$ for its fibre at the origin.

Write
\[
 E_m=\Lambda(K^m)/\bigoplus_{j\ge3}\Lambda^j(K^m)
     =K\oplus K^m\oplus\Lambda^2(K^m),
 \qquad N_m=1+m+\binom m2.
\]
Thus $E_m$ is the exterior algebra truncated after degree two.

\begin{theorem}\label{index:theorem-57002}\label{thm:fibre}
For the matrices, row and coefficient ring in \eqref{eq:ring}, there
are isomorphisms of algebras and right modules
\begin{equation}\label{eq:mainfibres}
 B_0\simeq E_m,\qquad M_0\simeq(E_m)_{E_m},\qquad
 \A_0\simeq\begin{pmatrix}K&E_m\\0&E_m\end{pmatrix}.
\end{equation}
The modules $B$ and $M$ each have $N_m$ minimal generators at $\m$.
Their generic ranks are four and two. Consequently
\[
 \rank_R\A=7,\qquad \dim_K\A_0=m^2+m+3.
\]
The specialization map $\A_0\to M_3(K)$ has image $K\oplus K$ and
kernel $J=\rad\A_0$. Its radical powers satisfy
\begin{equation}\label{eq:radicaldims}
 \dim_KJ=m^2+m+1,\qquad
 \dim_KJ^2=m^2,\qquad
 \dim_KJ^3=\binom m2,\qquad J^4=0.
\end{equation}
\end{theorem}

The three dimensions in this theorem measure different constructions.
The generic algebra acts as all $2\times2$ matrices on the state
corner and has an unrestricted marked row. At the origin, the
specialized controls and row vanish. In the module fibre their
classes survive because their defining relations have coefficients
in $\m$. Figure~\ref{fig:fibres} displays the resulting comparison.

The trace identities used below are classical. The anticommutator
relation appears explicitly in Teranishi's description of the trace
rings of generic $2\times2$ matrices \cite[\S4, (4.2)]{Teranishi};
the triple-product formula is another form of the same
Cayley--Hamilton identities. Our calculation concerns scalar extension
to the full ring of entries, the independent marked row, and the
specialization map of their triangular algebra. The proof includes
all relations needed for the fibre computation. The homological
comparison in Section~\ref{sec:tor} is the usual Tor sequence applied
to this explicit family.

\section{Generators and the exterior-algebra fibre}
\label{sec:generators}

The upper bound on the number of generators comes from reducing words
of length three. To obtain the fibre, one must also prove that no
relation among the reduced words has a nonzero constant coefficient.
The latter step uses the independence of two generic controls and the
grading by their entries.

\begin{lemma}[Word reduction]\label{index:lemma-57001}\label{lem:reduction}
Every word in $X_1,\ldots,X_m$ belongs to the $R$-span of
\begin{equation}\label{eq:basiswords}
 I,\quad X_i\ (1\le i\le m),\quad X_iX_j\ (i<j).
\end{equation}
\end{lemma}
\begin{proof}
For traceless $2\times2$ matrices over a commutative ring in which $2$ is invertible, polarization of Cayley--Hamilton gives
\begin{align}
 XY+YX&=\Tr(XY)I,\label{eq:anti}\\
 XYZ&=\tfrac12\Tr(XY)Z+\tfrac12\Tr(YZ)X
      -\tfrac12\Tr(XZ)Y+\tfrac12\Tr(XYZ)I.
      \label{eq:triple}
\end{align}
For completeness, the scalar part of $XYZ$ is
$\tfrac12\Tr(XYZ)I$. Subtracting it, the traceless part is the first
three terms on the right of \eqref{eq:triple}, as follows by applying
\eqref{eq:anti} twice. Equivalently, both identities follow by expanding
$X=\left(\begin{smallmatrix}a&b\\c&-a\end{smallmatrix}\right)$
and polarizing in its three entries.

Apply \eqref{eq:triple} to the first three letters of a word and
induct on its length. The remaining words have length at most two.
Equation~\eqref{eq:anti} orders the two distinct indices, and
$X_i^2=\tfrac12\Tr(X_i^2)I$ removes a repeated index.
\end{proof}

\begin{lemma}[Minimal generators]\label{index:lemma-57002}\label{lem:minimal}
The classes of the words in \eqref{eq:basiswords} are a $K$-basis of
$B_0$. The classes of the corresponding rows
\begin{equation}\label{eq:rowwords}
 h,\quad hX_i,\quad hX_iX_j\quad(i<j)
\end{equation}
are a $K$-basis of $M_0$.
\end{lemma}
\begin{proof}
Suppose that
\begin{equation}\label{eq:relation}
 f_0I+\sum_i f_iX_i+\sum_{i<j}f_{ij}X_iX_j=0,
 \qquad f_0,f_i,f_{ij}\in R.
\end{equation}
We show that every coefficient belongs to $\m$. First set $h=0$;
this does not alter any constant coefficient. In total degree zero,
\eqref{eq:relation} gives $f_0(0)=0$. In degree one, take the trace
to remove the scalar term. The independence of the entries of the
$X_i$ then gives $f_i(0)=0$ for every $i$.

Fix $i<j$. In the degree-two part of \eqref{eq:relation}, set all
other matrix variables to zero. It follows that
\[
 f_{ij}(0)X_iX_j\in
 \operatorname{span}_{K(a_i,b_i,c_i,a_j,b_j,c_j)}\{I,X_i,X_j\}.
\]
The four matrices $I,X_i,X_j,X_iX_j$ are independent over this
fraction field. Their coordinate determinant is a nonzero polynomial:
one specialization is
\[
 X_i=\begin{pmatrix}1&0\\0&-1\end{pmatrix},\qquad
 X_j=\begin{pmatrix}0&1\\1&0\end{pmatrix},
\]
for which the four matrices form a basis of $M_2(K)$. Hence
$f_{ij}(0)=0$. This proves minimality of \eqref{eq:basiswords}.

For a relation among \eqref{eq:rowwords}, take its component of degree
one in $(h_0,h_1)$. Its coefficient functions then have degree zero
in $h$, and the relation has the form $hC=0$, with $C$ a polynomial
linear combination of the matrices in \eqref{eq:basiswords}. Since
$h_0,h_1$ are independent, both rows of $C$ vanish. The matrix
argument above shows that every original relation coefficient has
zero constant term. The spanning assertions follow from
Lemma~\ref{lem:reduction}.
\end{proof}

\begin{proof}[Proof of \eqref{eq:mainfibres} and the rank assertions]
The trace coefficients in \eqref{eq:anti} and \eqref{eq:triple} vanish
at the coefficient origin. If $x_i$ is the class of $X_i$ in $B_0$,
then
\[
 x_i^2=0,\qquad x_ix_j=-x_jx_i,\qquad x_ix_jx_k=0.
\]
Thus the assignment $e_i\mapsto x_i$ gives a surjective algebra map
$E_m\to B_0$. Both sides have dimension $N_m$ by
Lemma~\ref{lem:minimal}, so this map is an isomorphism.
The map $E_m\to M_0$ that sends $u$ to the class of $hu$ is a
surjective right-module map between spaces of the same dimension;
it too is an isomorphism. The two vertex idempotents split the three
blocks of $\A$ as $R$-modules, giving the triangular description.

Over $\F(R)$, two generic controls generate $M_2(\F(R))$, by the
four-matrix independence just proved. Multiplication of that matrix
algebra by a nonzero row gives the full row space. Thus the generic
ranks of $B,M,\A$ are $4,2,7$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Latex,font=\small,
 box/.style={draw=Blue,rounded corners,align=center,inner sep=7pt},
 every path/.style={line width=.6pt}]
\node[box,text width=43mm] (source) at (-3.8,2.8)
 {$\A\subset M_3(R)$\\[3pt]
 the algebra over all coefficients};
\node[box,text width=48mm] (gen) at (3.8,2.8)
 {$\A\otimes_R\F(R)$\\[3pt]
 $\begin{pmatrix}\F(R)&\F(R)^2\\0&M_2(\F(R))\end{pmatrix}$\\[3pt]
 dimension $7$};
\node[box,text width=48mm] (fib) at (-3.8,0)
 {$\A/\m\A$\\[3pt]
 $\begin{pmatrix}K&E_m\\0&E_m\end{pmatrix}$\\[3pt]
 dimension $m^2+m+3$};
\node[box,text width=42mm] (im) at (3.8,0)
 {$\im(\A_0\to M_3(K))$\\[3pt]
 $Ke_1\oplus Ke_2$\\[3pt]dimension $2$};
\draw[->] (source)--node[above]{$\otimes_R\F(R)$}(gen);
\draw[->] (source)--node[left]{$\otimes_R K$}(fib);
\draw[->] (fib)--node[above]{evaluate}
 node[below]{$x_i,h\mapsto0$}(im);
\node[Coral,align=center] at (0,-1.65)
 {kernel of evaluation: $J=\rad\A_0$,\qquad
 $\dim J=m^2+m+1$};
\end{tikzpicture}
\caption{Module formation retains the classes of the controls and the
marked row at the coefficient origin. The represented matrices kill
those classes. The generic and special fibres are obtained by the
two displayed scalar extensions of the same $R$-algebra. The final
evaluation map has the full radical as its kernel.}
\label{fig:fibres}
\end{figure}

\section{The stationary projector and the full path algebra}
\label{sec:stationary}

Consider several stochastic transitions acting on the same state space,
together with the total mass and a terminal probability. Their compositions
generate a matrix algebra and a row module over the ring of their
coefficients. Passing to the mass-zero subspace simplifies the controls, but
the translations and the constant part of the probability still affect the
original experiment. A stationary projector retains those terms in a block
decomposition of the entire path algebra.

Here the \emph{path algebra} means the image of all composable words in the
specified maps, with the identity at each vertex. The coefficients remain in
the original ring or in the stated localization. Thus a linear combination
of words in this algebra need not itself be a stochastic protocol.

Let $R$ be a commutative ring and let the state module be $V=R^{n+1}$.
Fix a split mass covector $\ell:V\to R$, controls $T_0,\ldots,T_{m-1}$
with $\ell T_i=\ell$, and a readout $r:V\to R$. Let
$W=\ker\ell\simeq R^n$, put $A_0=T_0|_W$, and assume
\begin{equation}\label{eq:stationarydet}
 \delta=\det(I_W-A_0)\in R^\times.
\end{equation}
The source has one state vertex $V$ and one scalar vertex $R$, with arrows
$T_i,\ell,r$. Denote its path algebra by $\mathcal P$.

\begin{theorem}[The full path algebra]\label{index:theorem-57003}\label{thm:full-path}
Let $p_0(t)=\det(tI_W-A_0)$. The matrix
\begin{equation}\label{eq:stationaryprojector}
 P=\delta^{-1}p_0(T_0)
\end{equation}
is the projector $P=\pi\ell$, where $T_0\pi=\pi$ and $\ell\pi=1$.
In the decomposition $V=W\oplus R\pi$, write
\[
 T_i=\begin{pmatrix}A_i&v_i\\0&1\end{pmatrix},\quad
 v_0=0,\qquad r=(h,\gamma).
\]
Define $B=R\langle A_0,\ldots,A_{m-1}\rangle$,
$M=hB$ and $N=\sum_{i=1}^{m-1}Bv_i$. Then
\begin{equation}\label{eq:fullpath}
 \mathcal P\simeq
 \begin{pmatrix}
 R&M&R\\0&B&N\\0&0&R
 \end{pmatrix}\subseteq\End_R(R\oplus W\oplus R).
\end{equation}
The product $M\otimes_BN\to R$ is the row-column pairing.
The constant readout $\gamma$ and every original affine transition are
retained by this isomorphism.

If $n=2$ and $2$ is invertible in $R$, the state corner is spanned over
$R$ by control words of length at most five. Every row in the path algebra
is spanned by $\ell$ and the rows $rT_w$ with $|w|\le4$.
\end{theorem}

The hypothesis applies in particular to every real strictly positive
stochastic reference transition. Its contraction on the mass-zero space
forces $1$ to lie outside the spectrum of $A_0$. The theorem therefore
describes the full family of positive controlled experiments on its original
state space. It also applies to arbitrary coefficient rings on the open set
defined by \eqref{eq:stationarydet}.

\begin{proof}
The characteristic polynomial of $T_0$ is $(t-1)p_0(t)$. Since
$p_0(1)=\delta$ is a unit, the two factors are relatively prime. The
polynomial $\delta^{-1}p_0(t)$ is $0$ modulo $p_0$ and $1$ at $t=1$.
Cayley--Hamilton therefore gives
\[
 P^2=P,\qquad T_0P=P,\qquad P|_W=0,\qquad \ell P=\ell.
\]
For any $e$ with $\ell e=1$, set $\pi=Pe$. These identities give
$P=\pi\ell$ and the stated direct sum. In particular $P$ and $Q=I-P$
belong to the original control algebra.

Their matrix corners recover the specified maps:
\begin{equation}\label{eq:corner-recovery}
 QT_iQ=A_i,\qquad QT_iP=v_i\ell,\qquad
 rQ=h,\qquad \ell P=\ell.
\end{equation}
Thus each block in \eqref{eq:fullpath} is generated by the original arrows.
Conversely the displayed block space contains those arrows and is closed
under multiplication: $MB\subseteq M$, $BN\subseteq N$ and $MN\subseteq R$.
This proves the equality of algebras and preserves the pairing.

For $n=2$, put $X_i=A_i-\tfrac12\Tr(A_i)I_W$. The identities in
Lemma~\ref{lem:reduction} show that $B$ is spanned by
$I_W,X_i,X_iX_j$ with $i<j$. Write $s_i=\tfrac12\Tr(A_i)$.
The corresponding state operators are
\[
 Q,\quad (T_i-s_iI)Q,\quad
 (T_i-s_iI)(T_j-s_jI)Q.
\]
Since $P$ has degree two in $T_0$, these use at most four controls.
The translation blocks are spanned by their products with $(T_k-I)P$;
equivalently they are combinations of
\[
 (T_i-s_iI)(T_j-s_jI)(T_k-I)P
\]
and the shorter versions. These use at most five controls. The diagonal
mass block is $RP$. Finally $rQ B$ uses at most four controls after the
readout, and $rP=\gamma\ell$. This proves both length assertions.
\end{proof}

\begin{table}[ht]
\centering
\caption{The module fibres and specialized matrix images in
Theorems~\ref{thm:full-fibre} and~\ref{thm:fibre}, with
$N_m=1+m+\binom m2$. The stationary coefficient change retains the
original affine controls and readout.}
\label{tab:dimensions}
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}lccc@{}}
\toprule
Object & Generic rank & Module fibre & Matrix image\\
\midrule
State algebra $B$ & $4$ & $N_m$ & $1$\\
Readout module $M$ & $2$ & $N_m$ & $0$\\
Translation module $N$ & $2$ & $(m-1)N_m$ & $0$\\
Two-vertex algebra $\A$ & $7$ & $1+2N_m$ & $2$\\
Full marked algebra $\mathcal P$ & $11$ & $3+(m+1)N_m$ & $4$\\
\bottomrule
\end{tabular}
\end{table}

\begin{research}\label{index:research-57001}
Which positive-dimensional components of a three-state coefficient fibre contain pairwise inequivalent minimal stochastic realizations?
\end{research}

\section{The specialization kernel and its radical filtration}
\label{sec:radical}

Let $L=K^m\oplus\Lambda^2(K^m)$ be the augmentation ideal of $E_m$.
Then
\[
 L^2=\Lambda^2(K^m),\qquad L^3=0.
\]
The specialization sends every $x_i$ and every marked row word to
zero. Its kernel in the description \eqref{eq:mainfibres} is therefore
\begin{equation}\label{eq:kernelblocks}
 J=\begin{pmatrix}0&E_m\\0&L\end{pmatrix},\qquad
 J^2=\begin{pmatrix}0&L\\0&L^2\end{pmatrix},\qquad
 J^3=\begin{pmatrix}0&L^2\\0&0\end{pmatrix},\qquad J^4=0.
\end{equation}
The quotient by $J$ is $K\oplus K$. Since $J$ is nilpotent and the
quotient is semisimple, $J$ is the Jacobson radical. Taking dimensions
in \eqref{eq:kernelblocks} proves \eqref{eq:radicaldims} and completes
Theorem~\ref{thm:fibre}.

The radical layers have a direct word interpretation. There are two
vertex identities. The first radical layer consists of the $m$
control classes and the single marked row. Products of two controls
give $\Lambda^2(K^m)$, while a row followed by one control gives
another $m$ classes. A row followed by two controls forms the final
nonzero layer. Figure~\ref{fig:layers} gives these spaces and their
dimensions.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Latex,font=\small,
 box/.style={draw=Blue,fill=Pale,minimum width=95mm,minimum height=11mm,align=center},
 every path/.style={line width=.6pt}]
\node[box] (l0) at (0,0) {$\A_0/J:\quad e_1,\ e_2$
 \hspace{18mm}$\dim=2$};
\node[box] (l1) at (0,-1.55) {$J/J^2:\quad h,\ x_i$
 \hspace{14mm}$\dim=m+1$};
\node[box] (l2) at (0,-3.1) {$J^2/J^3:\quad hx_i,\ x_ix_j\ (i<j)$
 \hspace{6mm}$\dim=m+\binom m2$};
\node[box] (l3) at (0,-4.65) {$J^3:\quad hx_ix_j\ (i<j)$
 \hspace{12mm}$\dim=\binom m2$};
\draw[->] (l0)--node[right,fill=white,inner sep=2pt]{multiply by $h$ or $x_i$}(l1);
\draw[->] (l1)--node[right,fill=white,inner sep=2pt]{$x_ix_j=-x_jx_i$}(l2);
\draw[->] (l2)--node[right,fill=white,inner sep=2pt]{$x_ix_jx_k=0$}(l3);
\draw[decorate,decoration={brace,amplitude=5pt},Coral]
 (-5.05,-1.0)--node[left=6pt,align=center]{kernel of\\the matrix\\specialization}(-5.05,-5.2);
\end{tikzpicture}
\caption{The radical filtration records the order of multiplication.
The marked row contributes one extra nonzero layer after the state
algebra has reached degree two. Each label lists a basis of the indicated
quotient, with $1\le i\le m$ and $i<j$ where two indices occur.}
\label{fig:layers}
\end{figure}

\Needspace{7\baselineskip}
\begin{example}[Two controls]\label{ex:two}
When $m=2$, the state fibre has basis $1,x_1,x_2,x_1x_2$.
The triangular fibre has dimension nine, with basis
\[
 e_1,e_2,\ x_1,x_2,x_1x_2,\ h,hx_1,hx_2,hx_1x_2.
\]
Its radical powers have dimensions $7,4,1,0$, and its Loewy layers
have dimensions $2,3,3,1$. The generic rank remains seven, while the
represented origin fibre is the span of $e_1,e_2$.
For $m=3$ the corresponding dimensions are $15$ for the algebra and
$13,9,3,0$ for its radical powers.
\end{example}

\section{Scalar extension and equivariant endomorphisms}
\label{sec:tor}

The difference between the module fibre and the specialized image is
measured by a familiar homological invariant. We record the comparison
in a form that applies to any polynomial matrix algebra.

\begin{proposition}[Base change for a matrix submodule]\label{index:proposition-57001}\label{prop:tor}
Let $R$ be a commutative ring, let $E$ be a free $R$-module, and let
$A\subset E$. For every commutative $R$-algebra $S$ the specialization kernel is described by
\begin{equation}\label{eq:tor}
0\longrightarrow\Tor_1^R(E/A,S)
 \longrightarrow A\otimes_R S
 \longrightarrow\im(A\otimes_R S\to E\otimes_R S)
 \longrightarrow0.
\end{equation}
If $E=M_d(R)$ and $A$ is an $R$-subalgebra generated by specified
matrices, the final term is the algebra generated by their specialized
matrices. The first term identifies with a two-sided ideal of
$A\otimes_R S$.
\end{proposition}
\begin{proof}
Tensor $0\to A\to E\to E/A\to0$ with $S$ and use
$\Tor_1^R(E,S)=0$. The connecting map identifies the first term
with the kernel of specialization, giving \eqref{eq:tor}; see
\cite[\S10.75]{Stacks}. In the algebra case, specialization commutes
with multiplication of words, so its image is precisely the stated
generated algebra. Its kernel is a two-sided ideal.
\end{proof}

Applied to $\A\subset M_3(R)$ and $S=K=R/\m$, this gives
\begin{corollary}\label{index:corollary-57001}\label{cor:tor}
The specialization kernel of Theorem~\ref{thm:fibre} is canonically
\[
 \Tor_1^R(M_3(R)/\A,K)\simeq J.
\]
In particular this Tor group has dimension $m^2+m+1$, with the
algebra ideal structure and powers in \eqref{eq:kernelblocks}.
\end{corollary}

The defining state module gives a second base-change calculation.
Its equivariant endomorphisms are the matrices commuting with all
$X_i$.

\begin{proposition}\label{index:proposition-57002}\label{prop:commutant}
For the defining $B$-module $V=R^2$,
\[
 \End_B(V)=RI_2.
\]
The origin fibre of this module of endomorphisms maps to
$\End_{B_0}(V\otimes_RK)=M_2(K)$ with three-dimensional cokernel.
\end{proposition}
\begin{proof}
Over $\F(R)$, the algebra generated by the controls is $M_2(\F(R))$,
so its commutant consists of scalars. A scalar matrix with entries
in $R$ has its scalar in $R$, proving the first assertion. In the
specialized defining representation every $x_i$ acts as zero.
Therefore every $K$-linear endomorphism of $K^2$ is equivariant, and
the comparison is the inclusion $KI_2\subset M_2(K)$.
\end{proof}

This proposition concerns the state module. A morphism of the marked
system must also commute with its row map; that is an additional
equation. The algebra $\A$ retains that map explicitly.

\subsection{The affine translation and the constant readout}
\label{sec:origin}

For two arbitrary three-state stochastic controls, a fixed linear
change of coordinates separates total mass from the mass-zero plane.
Over the full coefficient ring the resulting maps and readout are
\[
 \begin{pmatrix}A_i&b_i\\0&1\end{pmatrix},\quad i=0,1,
 \qquad (h,\gamma),
\]
where the eight entries of $A_0,A_1$, the four translation entries,
and the three readout entries are independent. For example, if the
first two rows of the original transition are $p^i_{kj}$, then
\[
 (A_i)_{kj}=p^i_{kj}-p^i_{k2},\quad (b_i)_k=p^i_{k2},\quad
 h_j=e_j-e_2,\quad\gamma=e_2.
\]
The inverse sends $p^i_{kj}$ to $(A_i)_{kj}+(b_i)_k$ for $j<2$,
and sends $(e_0,e_1,e_2)$ to $(h_0+\gamma,h_1+\gamma,\gamma)$.
Thus no parameter has been discarded.

An origin shift $z'=z+t$ fixes $A_0,A_1,h$ and changes
$\xi=(b_0,b_1,\gamma)^{\mathsf T}$ by
\begin{equation}\label{eq:originmap}
 \xi\longmapsto\xi+Ht,\qquad
 H=\begin{pmatrix}I-A_0\\I-A_1\\-h\end{pmatrix}:
 R_0^2\longrightarrow R_0^5,
 \quad R_0=K[\text{entries of }A_0,A_1,h].
\end{equation}
Let $R_{\mathrm{aff}}=R_0[\text{entries of }b_0,b_1,\gamma]$ be
the full coefficient ring. Consequently the marked class
\[
 [\xi]\in(\operatorname{coker}H)\otimes_{R_0}R_{\mathrm{aff}}
\]
is invariant under a change of affine origin.

\begin{proposition}\label{index:proposition-57003}\label{prop:origin}
The map $H$ in \eqref{eq:originmap} has zero kernel over $R_0$, and
its cokernel has generic rank three. At a coefficient value $s$, its
kernel has dimension $2-\rank H(s)$ and its cokernel has dimension
$5-\rank H(s)$. The rank-at-most-one locus is defined by the ten
$2\times2$ minors of $H$, and its rank-zero locus by its ten entries.
\end{proposition}
\begin{proof}
The entries of $H$ are independent after an invertible affine change
of the ten coordinates of $R_0$. Thus $H$ is a generic $5\times2$
matrix, with full column rank over $\F(R_0)$. Since $R_0^2$ is
torsion-free, the global kernel is zero. The fibre dimensions and rank
loci follow from ordinary matrix rank and its minors.
\end{proof}

For a word $w=i_\ell\cdots i_1$, with $i_1$ applied first, the
complete output is
\begin{equation}\label{eq:affineword}
 hA_{i_\ell}\cdots A_{i_1}z+
 h\sum_{j=1}^{\ell}A_{i_\ell}\cdots A_{i_{j+1}}b_{i_j}+\gamma.
\end{equation}
The sum in this expression explains why the invariant state algebra
and row module must retain their affine companion when they are used
to describe the original experiment. The module
$(\operatorname{coker}H)\otimes_{R_0}R_{\mathrm{aff}}$, together
with its marked class $[\xi]$, records the translation and constant
readout under origin shifts.

\section{The complete stationary fibre and its positive neighbourhood}
\label{sec:full-proof}

The inverse change in \eqref{eq:stationarycoordinates} is defined wherever
$\delta$ is invertible. In particular, this change keeps every translation
coordinate. Centering at $p$ gives the controls and readout
\[
 \begin{pmatrix}A_0&0\\0&1\end{pmatrix},\qquad
 \begin{pmatrix}A_i&v_i\\0&1\end{pmatrix}\ (i\ge1),
 \qquad(h,\gamma).
\]
Theorem~\ref{thm:full-path} identifies their whole path algebra. To compute
its fibre, it remains to determine the left module
$N=\sum_{i\ge1}Bv_i$ and the pairing $M\otimes_BN\to R_{\rm st}$.

\begin{lemma}\label{index:lemma-57003}\label{lem:translation-fibre}
At the coefficient point in Theorem~\ref{thm:full-fibre},
\[
 B_0=E_m,\qquad M_0=(E_m)_{E_m},\qquad
 N_0={}_{E_m}(E_m^{\oplus(m-1)}).
\]
The specialized pairing $M_0\otimes_{E_m}N_0\to K$ is zero.
\end{lemma}
\begin{proof}
The scalar traces of the $A_i$ are independent coefficients, so adjoining
them does not change the proof of Theorem~\ref{thm:fibre}. Localization at
$\delta$, whose value at the point is one, also leaves the module fibre
unchanged. This proves the assertions for $B$ and $M$.

The columns $v_j,X_iv_j,X_iX_kv_j$ with $i<k$ span $N$. Consider a relation
among them and take its part of total degree one in the independent entries
of all $v_j$. For each $j$ the resulting coefficient matrix annihilates the
independent column $v_j$, so that matrix is zero. The constant-coefficient
argument in Lemma~\ref{lem:minimal}, applied to that matrix relation, shows
that every original relation coefficient vanishes at the specified point.
Thus these $(m-1)N_m$ columns give a basis of $N_0$. Multiplication by the
$X_i$ identifies each group with the regular left module of $E_m$.

Every scalar pairing of a row word and a column word contains an entry
of $h$ and an entry of $v_j$. Its value at the point is zero. The receiving
upper-right block is the free scalar module generated by the mass arrow,
so this vanishing is precisely the specialized multiplication map.
\end{proof}

\begin{proof}[Algebraic assertions of Theorem~\ref{thm:full-fibre}]
The three vertex idempotents split the blocks of $\mathcal P$ as modules.
Lemma~\ref{lem:translation-fibre} gives \eqref{eq:full-fibre}. Over the
fraction field, $B=M_2$, $M$ is the full row space and $N$ the full column
space. Hence the generic rank is $1+4+1+2+2+1=11$.

Let $L=K^m\oplus\Lambda^2(K^m)$ be the radical of $E_m$. In the block
description of \eqref{eq:full-fibre},
\begin{equation}\label{eq:full-J}
 J=\begin{pmatrix}0&E_m&K\\0&L&E_m^{\oplus(m-1)}\\0&0&0\end{pmatrix},
 \qquad
 I=\begin{pmatrix}0&E_m&0\\0&L&E_m^{\oplus(m-1)}\\0&0&0\end{pmatrix}.
\end{equation}
The direct mass arrow survives matrix specialization, as do the three
diagonal identities. All other displayed classes vanish. This proves the
image and the formula for $I$. The quotient by $J$ is $K^3$, while
$J$ is nilpotent, so $J$ is the Jacobson radical.

Since the row-column pairing is zero in the fibre,
\begin{align*}
 J^2=I^2&=\begin{pmatrix}0&L&0\\0&L^2&L^{\oplus(m-1)}\\0&0&0\end{pmatrix},\\
 J^3=I^3&=\begin{pmatrix}0&L^2&0\\0&0&(L^2)^{\oplus(m-1)}\\0&0&0\end{pmatrix},
 \qquad J^4=0.
\end{align*}
Taking dimensions gives \eqref{eq:full-kernel-dim}--\eqref{eq:full-radical}.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Latex,font=\small,
 nodebox/.style={draw=Blue,fill=Pale,rounded corners,minimum width=26mm,minimum height=11mm,align=center}]
\node[nodebox] (out) at (-4.7,1.6) {output\\$K$};
\node[nodebox] (state) at (0,-.4) {mass-zero space\\$E_m$};
\node[nodebox] (mass) at (4.7,1.6) {mass\\$K$};
\draw[->,Teal,thick] (state)--node[below left,align=center]{$E_m$\\readout words}(out);
\draw[->,Blue,thick] (mass)--node[below right,align=center]{$E_m^{\oplus(m-1)}$\\translation words}(state);
\draw[->,Coral,thick] (mass)--node[above]{the direct mass observation survives}(out);
\node[align=center,text width=116mm] at (0,-2.2)
 {The composite through the mass-zero vertex specializes to zero:\\[3pt]
 $hB\otimes_B\sum_iBv_i\longrightarrow R_{\rm st},\quad
 hX_u\otimes X_vv_i\longmapsto hX_uX_vv_i\longmapsto0$.};
\node[align=center,text width=116mm] at (0,-3.7)
 {$\dim\mathcal P_0=3+(m+1)N_m$\qquad
 $\dim\im(\mathcal P_0\to M_4(K))=4$.};
\end{tikzpicture}
\caption{The full marked special fibre retains two different paths from
mass to output. The path through the mass-zero vertex is the original
row-column pairing and vanishes at the constant experiment. The direct mass
arrow remains nonzero. Thus the specialization kernel omits one radical
direction, which explains the one-dimensional difference between $I$ and $J$
in \eqref{eq:full-J}.}
\label{fig:full-path}
\end{figure}

\begin{corollary}\label{index:corollary-57002}\label{cor:full-tor}
For the defining inclusion $\mathcal P\subseteq M_4(R_{\rm st})$,
\[
 \Tor_1^{R_{\rm st}}(M_4(R_{\rm st})/\mathcal P,K)\simeq I.
\]
Its dimension is $(m+1)N_m-1$. Under this identification, the ideal $I$
has the powers stated in \eqref{eq:full-radical}. In particular, the full source has a nonflat
coefficient fibre for every $m\ge2$.
\end{corollary}
\begin{proof}
Apply Proposition~\ref{prop:tor}. The fibre dimension is at least fifteen,
whereas the generic rank is eleven. A finite flat module over the local
coefficient ring would be free of that generic rank.
\end{proof}

\subsection{A uniform positive parameter box}

Let $p_0,p_1$ differ from $1/3$ by at most $u=1/96$. Put
\[
 \pi=(p_0,p_1,1-p_0-p_1)^{\mathsf T},\quad
 J_0=\begin{pmatrix}1&0\\0&1\\-1&-1\end{pmatrix},\quad
 L_p=\begin{pmatrix}1-p_0&-p_0&-p_0\\-p_1&1-p_1&-p_1\end{pmatrix}.
\]
Assume that every entry of $A_i,v_i,h$ and $\gamma-1/2$ has absolute
value at most $u$, with $v_0=0$. The physical controls and effect are
\begin{equation}\label{eq:full-positive}
 T_i=\pi\mathbf1^{\mathsf T}
       +J_0(A_iL_p+v_i\mathbf1^{\mathsf T}),\qquad
 r=\gamma\mathbf1^{\mathsf T}+hL_p.
\end{equation}
These formulas retain every independent stationary-chart parameter.

\begin{proof}[Positive bounds in Theorem~\ref{thm:full-fibre}]
Every entry of $L_p$ has absolute value at most one. Thus the first two
coordinates of each perturbation column in \eqref{eq:full-positive} have
absolute value at most $3u$, and the last at most $6u$. Since
$\min_j\pi_j\ge1/3-2u$, every transition entry is at least
$1/3-8u=1/4$.

For two columns, the constant term and $v_i$ cancel. Their difference is
$J_0A_i(e_j-e_k)$, where $e_3=0$ in the two-dimensional coordinates.
Each of the first two entries has absolute value at most $2u$, and the
last has absolute value at most $4u$. Half the $\ell^1$ norm is therefore
at most $4u=1/24$. Finally,
$|r_j-1/2|\le u+2u=1/32$, which proves the readout bounds.

The norm of $A_0$ is less than one in a matrix norm, so $\delta\ne0$
throughout this box. At its centre every transition is the uniform
constant channel and the readout is $1/2$.
\end{proof}

\section{Strictly positive three-state Markov systems}
\label{sec:markov}

The same family occurs in classical stochastic dynamics in a
neighbourhood of a strictly positive constant channel. Let
$A_i=(a_{rs}^{(i)})_{r,s=1}^2$ be unrestricted real $2\times2$
matrices and let $z=(p_0,p_1)^{\mathsf T}$ describe a probability
vector $(p_0,p_1,p_2)$ with $p_2=1-p_0-p_1$. Consider
\begin{equation}\label{eq:affine}
 z\longmapsto A_i z+\begin{pmatrix}1/3\\1/3\end{pmatrix},
 \qquad g(z)=\tfrac12+hz.
\end{equation}
The complete linear map on $(p_0,p_1,p_2)$ is the column-stochastic
matrix
\begin{equation}\label{eq:stochastic}
 T_i=\begin{pmatrix}
 \frac13+a_{11}^{(i)}&\frac13+a_{12}^{(i)}&\frac13\\
 \frac13+a_{21}^{(i)}&\frac13+a_{22}^{(i)}&\frac13\\
 \frac13-a_{11}^{(i)}-a_{21}^{(i)}&
 \frac13-a_{12}^{(i)}-a_{22}^{(i)}&\frac13
 \end{pmatrix}.
\end{equation}
Thus the translation in \eqref{eq:affine} is retained in the full
three-state system. Differences of probability vectors lie in the
invariant mass-zero plane. In coordinates on this plane the control
is $A_i$, and the linear part of the readout is $h$.

\begin{proposition}\label{index:proposition-57004}\label{prop:markov}
If every entry of every $A_i$ and of $h$ has absolute value at most
$1/24$, then every entry of $T_i$ is at least $1/4$. Its Dobrushin
contraction coefficient is at most $1/6$, and
\[
                  11/24\le g(z)\le13/24
\]
for every probability vector. The traceless controls
$X_i=A_i-\tfrac12\Tr(A_i)I$ and the row $h$ on the mass-zero plane
give the algebra and module of Theorem~\ref{thm:fibre}, after adjoining
the independent scalar traces. At $A_i=h=0$, every full transition is
a strictly positive constant channel and the readout is constant.
\end{proposition}
\begin{proof}
The smallest possible entry in \eqref{eq:stochastic} is
$1/3-2/24=1/4$. The Dobrushin coefficient is half the largest
$\ell^1$ distance between two columns. If
$u=1/24$, two columns differ by a vector
$(d_1,d_2,-d_1-d_2)^{\mathsf T}$ with $|d_1|,|d_2|\le2u$.
Hence their total-variation distance is at most
\[
 \tfrac12\bigl(|d_1|+|d_2|+|d_1+d_2|\bigr)\le4u=\tfrac16.
\]
The readout estimate follows from
$|hz|\le u(p_0+p_1)\le u$.

Since scalar matrices already belong to the coefficient algebra,
$R\langle A_1,\ldots,A_m\rangle
=R\langle X_1,\ldots,X_m\rangle$.
The change from the four entries of each $A_i$ to its trace and three
traceless entries is an invertible linear change of variables.
Adjoining the traces is a polynomial extension of \eqref{eq:ring};
specializing them to zero preserves every fibre and radical formula.
The last assertion follows directly from \eqref{eq:stochastic}.
\end{proof}

The contraction and readout bounds hold on a full parameter box.
The algebraic fibre computation therefore occurs within a family of
ordinary positive stochastic experiments. Its marked invariant
module comes with the affine translation and the full transition
matrices \eqref{eq:stochastic}.

\section{Coefficient fibres in arbitrary state dimension}
\label{sec:question}

For three-state systems the mass-zero space has dimension two. Polarized
Cayley--Hamilton identities then reduce every word to length two over
the full coefficient ring, and the surviving fibre is a truncated
exterior algebra. In higher state dimension the same stationary
projector reduces the problem to generic matrix words and their marked
row and column modules.

Let $K$ be any field. For integers $n\ge1$ and $m\ge2$, take independent
$n\times n$ matrices $A_0,\ldots,A_{m-1}$, a row $h$, and columns
$v_1,\ldots,v_{m-1}$ over their full polynomial coefficient ring, localized
at $\det(I-A_0)$. Define
\[
 B=R\langle A_0,\ldots,A_{m-1}\rangle,\quad
 M=hB,\quad N=\sum_{i=1}^{m-1}Bv_i,\quad
 \mathcal P=\begin{pmatrix}R&M&R\\0&B&N\\0&0&R\end{pmatrix}.
\]
The row-column product is inherited from matrix multiplication. The
coefficient fibre at the common zero of the entries agrees with the fibre
formed before localization. Grade this fibre by total degree in the
matrix, row and column entries.

This block description holds for the state model in every
dimension and characteristic. Translate by the stationary vector
of control zero. The state matrices become
$\bigl(\begin{smallmatrix}A_i&v_i\\0&1\end{smallmatrix}\bigr)$ with
$v_0=0$. Evaluating the characteristic polynomial of $A_0$ on
$T_0$ and dividing by its value at one gives the stationary
projector. Its complement isolates $B$. Multiplying by the
two projectors extracts the column generators and the marked
row. The mass row gives the direct upper-right block. Conversely
these blocks contain all generators and are closed under products.

\begin{theorem}[Sharp threshold for representation type]\label{index:theorem-800001}\label{wild}
For at least two states and at least two controls, the constant
coefficient fibre $\mathcal P_0$ has finite representation type
exactly for two states and two controls. In every other case it
is wild, already through a quotient with radical square zero.
This holds over every field. In the notation above the number of
states is $n+1$.
\end{theorem}
\begin{proof}
First suppose $n\ge2$. Kill the last vertex and degrees at least
two. In degree zero the two surviving diagonal idempotents are
independent. In degree one the middle vertex has the independent
loops $A_i$ and there is an arrow $h$ from it to the first vertex,
using left modules. Indeed a linear combination of the generic
$A_i$ lying in the degree-one coefficient ideal times the degree-zero
algebra must be scalar. An off-diagonal entry forces every coefficient
to vanish. The arrow cannot be lost since this block has no degree
zero. Retain just two loops and the arrow.

If $n=1$, then $B=R$, $M=hR$ and $N=(v_1,\ldots,v_{m-1})$.
The fibre has one arrow $2\to1$, one arrow $3\to1$ and $m-1$
arrows $3\to2$. The last multiplicity follows by reducing the
independent variables modulo the coefficient ideal times $N$.
All products of two arrows vanish since $h v_i$ becomes zero in
the free upper-right block. For $m\ge3$ kill the arrow $2\to1$
and retain two arrows $3\to2$ and the arrow $3\to1$.

Here is a single representation embedding for both quotients.
Given a vector space $V$ with two arbitrary endomorphisms $X,Y$,
put $U=V^3$, $W=V^4$, $L=V^2$. The two parallel maps $U\to W$
and the third map $U\to L$ are
\[
 (a,b,c)\mapsto(a,b,c,0),\qquad (a,b,c)\mapsto(0,a,b,c),
 \qquad (a,b,c)\mapsto(b-Xa,c-Ya).
\]
In the loop case put $U\oplus W$ at the common vertex and let
all maps kill $W$. This functor is exact and is given by matrices
over the free algebra on $X,Y$. For maps between two such diagrams,
the first two inclusions force the maps of $U,W$ to be respectively
three and four copies of one map $T:V\to V'$. Indeed comparison
of the two overlapping columns forces constant blocks on each
diagonal and zero blocks on every off-diagonal. Preservation of
the kernel $\{(a,Xa,Ya)\}$ of the last surjection says exactly
$TX=X'T$ and $TY=Y'T$. Surjectivity determines the map of $L$.
In the loop case $W$ is the sum of the two images, hence intrinsic,
and the extra maps $U\to W'$ form a square-zero ideal.
Consequently the functor reflects isomorphisms and preserves
indecomposables, since a square-zero ideal contains no nonzero
idempotent. This proves wildness.

Finally for $n=1,m=2$, split each vertex into a complement of
the incoming images and their span. Every arrow factors from
a complement to a span. The resulting separated quiver has
nonisolated part
\[
                  2^+\longrightarrow 1^-
                \longleftarrow 3^+\longrightarrow 2^- .
\]
This is a path of type $A_4$. Its representations are sums of
intervals over every field, by Gaussian elimination from the
two ends (or the type $A$ classification~\cite{Gab}). Joining the two
spaces at each original vertex preserves direct sums. Only
finitely many indecomposables can therefore occur.
\end{proof}

\begin{corollary}\label{index:corollary-800001}\label{wild-positive}
A strictly positive, uniformly contracting three-state family with
just two controls can have wild coefficient fibre and a defining
matrix image of finite representation type.
\end{corollary}
\begin{proof}
Use the box of Theorem~\ref{thm:full-fibre}. The matrix image
$\operatorname{UT}_2(K)\oplus K$ classifies a single linear map
and an independent vector space, so its indecomposables are the
two endpoint simples, the identity on a line and the last simple.
Apply Theorem~\ref{wild} to the coefficient fibre.
\end{proof}

\begin{research}\label{index:research-57002}\label{q:all-dimensions}
Determine the graded algebra $\mathcal P_0$ for arbitrary $n$ and $m$:
find uniform presentations and Hilbert series for its state algebra,
row and column modules, and hence its multiplication and radical filtration.
\end{research}

Theorem~\ref{thm:full-fibre} answers this question for $n=2$ and every
$m$. A formula in all dimensions would describe the coefficient
singularities of finite controlled stochastic systems independently of
the number of controls. The central difficulty is to identify which
polynomial matrix identities leave relations with nonzero constant
coefficients after passage to the fibre.

\appendix
\section{A free binary path algebra and its comparison matrix}
\label{app:binary}

A two-state stochastic family gives a small example in which the
entire comparison with a familiar matrix algebra has one determinant.
Over $R'=K[a,b,c,d,u,v]$, take
\[
 T_0=\begin{pmatrix}1-a&b\\a&1-b\end{pmatrix},\qquad
 T_1=\begin{pmatrix}1-u&v\\u&1-v\end{pmatrix},\qquad
 \ell=(1,1),\quad r=(c,d).
\]
The two-vertex matrix algebra contains the state controls, the mass
row, the readout row, and the two vertex identities.

\Needspace{13\baselineskip}
\begin{proposition}\label{index:proposition-57005}\label{prop:binary}
This algebra is free of rank six over $R'$, with basis
$(\ell,r,T_0,T_1,e_{\rm scalar},e_{\rm state})$. A constant change of
carrier basis gives an injective algebra homomorphism to
$\operatorname{UT}_3(R')$ whose coefficient matrix is
\begin{equation}\label{eq:binarycomparison}
 C=\begin{pmatrix}
 0&0&0&0&1&0\\
 0&c-d&0&0&0&0\\
 1&c&0&0&0&0\\
 0&0&1-a-b&1-u-v&0&1\\
 0&0&-a&-u&0&0\\
 0&0&1&1&0&1
 \end{pmatrix},
 \qquad \det C=(c-d)(av-bu).
\end{equation}
It becomes an isomorphism when $(c-d)(av-bu)$ is inverted.
Over the full coefficient ring its cokernel is presented by $C$.
\end{proposition}
\begin{proof}
Write $N_i=T_i-I$. Each $N_i$ is a column $(-1,1)^{\mathsf T}$
times a row, so
\[
 N_0N_1=-(a+b)N_1,\quad N_1N_0=-(u+v)N_0,
 \quad N_0^2=-(a+b)N_0,
 \quad N_1^2=-(u+v)N_1.
\]
The state corner is therefore spanned by $I,T_0,T_1$. Moreover,
\[
 \ell T_i=\ell,\qquad
 rT_0=(1-a-b)r+(ad+bc)\ell,
 \quad rT_1=(1-u-v)r+(ud+vc)\ell.
\]
Thus the six stated elements span an algebra containing every
generator. Order the full carrier as scalar, $(1,-1)$, $(1,0)$;
the change-of-basis matrix is
\[
 P=\begin{pmatrix}1&0&0\\0&1&1\\0&-1&0\end{pmatrix}.
\]
Conjugating the six generators by $P$ gives
\eqref{eq:binarycomparison}, in the upper-triangular matrix-unit
basis $(E_{11},E_{12},E_{13},E_{22},E_{23},E_{33})$.
Its displayed determinant is nonzero in the domain $R'$, so the
generators are independent. Conjugation preserves multiplication,
proving all assertions.
\end{proof}

The factor $c-d$ measures whether the readout distinguishes the two
states. The factor $av-bu$ measures the independence of the two
transition directions after the mass coordinate is separated. The
whole matrix $C$ retains the specialization information on either
vanishing locus.

\par\smallskip\noindent\textit{Acknowledgement.}
ChatGPT assisted with mathematical arguments, calculations, figures and exposition.


\begin{thebibliography}{99}\raggedright
\bibitem{Teranishi} Y. Teranishi, \emph{Explicit descriptions of trace rings of generic $2$ by $2$ matrices}, Nagoya Mathematical Journal \textbf{121} (1991), 149--159. \href{https://doi.org/10.1017/S0027763000003433}{doi:10.1017/S0027763000003433}.
\bibitem{Stacks} The Stacks Project Authors, \emph{The Stacks Project}, Section 10.75, Tor groups and flatness. \href{https://stacks.math.columbia.edu/tag/00LY}{Tag 00LY}.
\bibitem{Gab} P. Gabriel, \emph{Unzerlegbare Darstellungen I}, Manuscripta Math. \textbf{6} (1972), 71--103.
\end{thebibliography}
\end{document}